\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\noindent\bd{#1}\enspace}
\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}

\let\sq\pmark
\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}

\newcommand{\thmbox}[2]{\par\vspace{10pt}\hairline\vspace{7pt}\orient{#1}\par\nobreak{#2\par}\vspace{7pt}\hairline\vspace{7pt}}
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}

\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}

\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}
\newcommand{\figcaption}[2]{\par\vspace{2pt}{\small\bd{Figure #1.}\enspace #2\par}\vspace{5pt}}

\newcommand{\entry}[2]{\par\noindent\hangindent=1.7em\hangafter=1%
  \makebox[1.7em][l]{\textcolor{jade}{\sffamily\bfseries #1}}#2\par}
\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}

\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={Square-free words from adaptive lists},pdfsubject={An exact comparison for three-letter lists, version 6},pdfkeywords={combinatorics on words, online nonrepetitive colouring, Thue, formal languages}}
\field{COMBINATORICS ON WORDS}\version{Version 7}\paperdate{24 December 2026}
\shorttitle{Square-free words from adaptive lists}
\footlinks{\href{\question}{The original conjecture}\slashsep\hyperref[sec:replay]{Reproducing the computation}}
\newcommand{\question}{https://arxiv.org/pdf/2611.26768\#page=13}
\newcommand{\early}{https://arxiv.org/pdf/2104.09965v2\#page=10}
\newcommand{\lts}{https://lefttosolve.com/p/square-free-words-from-three-letter-lists}
\newcommand{\pos}[1]{\left[#1\right]_{+}}
\newcommand{\ee}{\varepsilon}
\begin{document}
\papertitle{Square-free words\\from adaptive lists}{Directed by Sinity. Proofs, Lean code and text by AI systems. No human mathematical review.}
A \emph{square} is two consecutive copies of the same nonempty block. For example,
\word{012102} is square-free, whereas \word{01\textcolor{clay}{2020}} ends in a square.
Write $T_n$ for the number of square-free words of length $n$ on the alphabet
$\{0,1,2\}$. What happens if the available letters can change at every step?

\thmbox{THEOREM}{In a rooted tree of depth $n$, give every vertex at depth less than $n$ three children.
Label its three outgoing edges by distinct letters, with no restriction on how the
labels at different vertices are related. Then
\[ \mbox{\color{ink}\fontsize{14.8}{19}\selectfont$\#\{\text{square-free paths of length } n \text{ from the root}\}
     \ \ge\ \textcolor{jade}{T_n}$\,.}\]
The bound is sharp for every $n$. Giving the same three letters at every vertex
attains equality.}

This has a consequence for graphs: \hyperref[sec:cycles]{every cycle can be coloured without repetitions from any
lists of four colours}, in at least $4\,T_{n-1}$ ways if it has $n$ vertices. Four colours also suffice for a cycle with one chord. That such colourings of cycles exist was an open question in two surveys. It also follows at once from Rosenfeld's theorem of November 2026; the count is ours.

\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering
\begin{tikzpicture}[x=6.6mm,y=10mm,line cap=round,font=\sffamily\footnotesize]
\newcommand{\alive}[4]{\draw[jade,line width=.8pt] (#2,-1)--(#2+#3,-2);
  \node[circle,fill=jade,text=white,inner sep=0pt,minimum size=10.5pt,font=\ttfamily\footnotesize] at (#2+#3,-2) {#4};}
\newcommand{\dead}[4]{\draw[clay,densely dashed,line width=.7pt] (#2,-1)--(#2+#3,-2);
  \node[circle,draw=clay,fill=white,text=clay,inner sep=0pt,minimum size=10.5pt,line width=.6pt,font=\ttfamily\footnotesize] at (#2+#3,-2) {#4};}
\newcommand{\treetop}{\foreach \x/\l in {-3/0,0/1,3/2}{\draw[muted,line width=.8pt] (0,0)--(\x,-1);}
  \fill[ink] (0,0) circle (2.4pt);}
\newcommand{\letters}{\foreach \x/\l in {-3/0,0/1,3/2}{
  \node[circle,fill=ink,text=white,inner sep=0pt,minimum size=10.5pt,font=\ttfamily\footnotesize] at (\x,-1) {\l};}}
\begin{scope}\treetop
\dead{0}{-3}{-.9}{0}\alive{0}{-3}{0}{1}\alive{0}{-3}{.9}{2}
\alive{1}{0}{-.9}{0}\dead{1}{0}{0}{1}\alive{1}{0}{.9}{2}
\alive{2}{3}{-.9}{0}\alive{2}{3}{0}{1}\dead{2}{3}{.9}{2}\letters
\node[text=ink,font=\sffamily\small] at (0,-2.72) {always $\{0,1,2\}$: \textbf{6} words};\end{scope}
\begin{scope}[xshift=76mm]\treetop
\dead{0}{-3}{-.9}{0}\alive{0}{-3}{0}{1}\alive{0}{-3}{.9}{2}
\alive{1}{0}{-.9}{0}\dead{1}{0}{0}{1}\alive{1}{0}{.9}{2}
\alive{2}{3}{-.9}{0}\alive{2}{3}{0}{1}\alive{2}{3}{.9}{3}\letters
\node[text=ink,font=\sffamily\small] at (0,-2.72) {$\{0,1,3\}$ after \word{2}: \textbf{7} words};\end{scope}
\end{tikzpicture}
\par}\vspace{5pt}
\figcaption{1}{Words of length two. Dashed branches end in a square. Left: the same three letters at every vertex,
$T_2=6$ words. Right: after \word{2} the letters \word{0}, \word{1}, \word{3} are offered instead, which leaves seven.}
\end{minipage}\par\addvspace{4pt}

The outgoing list can depend on the entire word already read. Restricting the list to
depend only on depth gives the fixed-list conjecture. Rosenfeld raised both versions
in \href{\early}{2021} and returned to them in \href{\question}{2026}, after proving
a lower bound of order $(5/4)^n$ and the existence of an online strategy for
avoiding squares indefinitely.

We prove the exact count by comparing each subtree with continuations over a
fixed alphabet. When a fourth letter enters, a long repetition may escape a
short check. We identify two earlier edges of that repetition and show how the
surplus at those edges covers the entire loss. This leaves a finite collection of
integer inequalities. A single stabilized vector suffices for all remaining lengths.

For lists fixed in advance the minimum is attained only in the obvious way:
\hyperref[sec:rigid]{Section 12} proves in Lean that equality forces every list
to be the same three letters. The same comparison holds for lists of any size $q\ge4$;
this is proved, also in Lean, in our later paper~\cite{9}. \hyperref[sec:evidence]{Section 13} keeps the exact
computations that suggested it.

\subsection*{Colouring cycles from lists}\phantomsection\label{sec:cycles}
A colouring of the vertices of a graph is \emph{nonrepetitive} if no path has a colour sequence
of the form $XX$. A graph is \emph{nonrepetitively $k$-choosable} if such a colouring
exists whenever each vertex must take its colour from a given list of $k$ colours.

\stmt{COROLLARY} Let $n\ge3$, and give each vertex of the cycle $C_n$ a list of four colours. Then at least
$4\,T_{n-1}$ colourings from these lists are nonrepetitive. In particular, every cycle is
nonrepetitively $4$-choosable.
\pf Let $v_1,\dots,v_n$ be the vertices in order. Choose any colour $c$ from the list of $v_1$ and delete $c$ from the
other lists. They still have at least three colours. By the theorem the path $v_2\cdots v_n$ has at least
$T_{n-1}$ nonrepetitive colourings from them. In each of these colourings of the cycle, a path through $v_1$
contains the colour $c$ exactly once, so its sequence is not of the form $XX$. A path that avoids $v_1$ is part
of $v_2\cdots v_n$. The four choices of $c$ give different colourings. Finally $T_{n-1}>0$, by Thue's theorem \cite{4}. \sq

The lists may even be revealed one at a time around the cycle, each depending on the colours chosen so far: there are still at least $4\,T_{n-1}$ nonrepetitive colourings that follow the lists. Lean has checked the corollary (\lean{SquareFreeCycles.count}, \lean{SquareFreeCycles.exists_colouring}) and this stronger form (\lean{SquareFreeCycles.adaptive_count}). 

Dujmovi\'c, Joret, Kozik and Wood asked whether every cycle is nonrepetitively $4$-choosable, and proved the bound $5$ by the same deletion of one colour \cite{8}. The question is repeated in the survey \cite[Question~13]{5}. The first question of \cite[Open Problem~3.9]{6} is whether lists of four colours suffice for infinitely many
cycles; its other questions are not touched here. We found no published answer. But the existence of the colourings also follows at once from the theorem that Rosenfeld
posted on 23~November 2026: lists of three letters always admit square-free words of every length \cite[Theorem~1.1]{2}. With the same proof it gives the
corollary without the number. What we add is the count $4\,T_{n-1}$. It is attained for $n=3$, but not in general, and
on a cycle equal lists are not the worst case among lists revealed one at a time: for $n=6$ an exact computation gives $408$ colourings from equal lists
and a minimum of $360$.

For $n=5,7,9,10,14,17$ lists of three colours do not suffice, because these cycles have no nonrepetitive colouring with three
colours. For all other $n\ge3$ three colours are enough if all lists are equal, as Currie proved \cite{7}. Which cycles are nonrepetitively $3$-choosable remains open.

The same argument works for some other graphs. \emph{If deleting $k$ vertices leaves disjoint paths, then the graph is
nonrepetitively $(k+3)$-choosable.} Give the $k$ vertices different colours and delete these from all other lists. The remaining paths have
nonrepetitive colourings from what is left, by the theorem, and a path through one of the $k$ vertices has the colour of that vertex only once. So four
colours suffice for a path with one more vertex joined to any of its vertices, and for a cycle with one chord. Lean has checked
these three statements (\lean{CheckPathsDeleted.exists_nonrepetitive}, \lean{path_and_vertex}, \lean{cycle_and_chord}).

\lead{Verification.}Lean 4 checks the fixed and adaptive theorems and the
rigidity theorem of Section 12; Section 10 states exactly what ran.
The \href{https://github.com/Sinity/words-from-lists}{source repository} includes the formal proofs and two exact computational checks.

\parttitle{1}{Comparing continuations}

Write $F(s,j)$ for the number of ways to append $j$ letters to a word $s$ on a fixed
three-letter alphabet while keeping the whole word square-free. Assign zero if
$s$ already contains a square. The names of the letters do not matter, and any word
on fewer letters can be embedded into a three-letter alphabet. In particular,
$T_j=F(\ee,j)$ for the empty word $\ee$.

For a word $u$ of the tree let $S(u)$ be its longest suffix using at most three
letters. Its alphabet is the \emph{palette}. Once three different letters have appeared,
these are the first three distinct letters encountered when reading $u$ backwards.
An edge is \emph{fresh} if its letter lies outside a palette of size three. In all other
cases its fee, defined below, is zero.

\subsection*{The reference scale}
Set $p=13$ and $k_0=50$. We use a positive sequence $W$ to measure the relative
sizes of continuation counts. In Sections 8 and 9 we construct $W$ and prove
\begin{equation}
  \beta W_j\le W_{j+1}\le A W_j,\qquad
  \beta=1.30143,\quad A=1.30177 .                         \tag{1}
\end{equation}
For every square-free ternary $s$ of length $3$ through $p$, the computation gives
the exact values $F(s,j)$ for $0\le j<k_0$ and constants
$\ell_s,u_s$ such that
\begin{equation}
    \ell_s W_j\le F(s,j)\le u_s W_j \qquad (j\ge k_0).     \tag{2}
\end{equation}
For example, $\ell_{\word{012}}=0.999008$ and $u_{\word{012}}=1.000407$.
The width of the largest interval among the 217 histories, up to permutation,
is $0.002803$. All decimal constants in the proof are exact rationals.

We use the upper bound
\[
 M_0(s)=\max\left\{u_s,\ \max_{0\le j<k_0}\frac{F(s,j)}{W_j}\right\},
\]
rounded up to a multiple of $10^{-6}$. For $|s|>p$ use $M_0$ of its last $p$
letters. A continuation of the whole word is a continuation of every suffix,
so this convention preserves the upper bound.

\subsection*{Why a comparison needs two kinds of information}
The count $F(S(u),j)$ tests continuations on the palette against the ternary
suffix alone. As the example in Section 3 shows, even the final letter of a
missed square may belong to the current palette. A fresh letter can also have
occurred earlier. The short
periods at which it can complete a square are determined by a window of
letters and their overlaps. Long squares require a second argument. We give
that argument first, so that the finite check in Sections 6 and 7 has a precise
list of inequalities to verify.

\parttitle{2}{Accounting on the tree}

Identify a vertex with the word on its path from the root. This is unambiguous
because the labels of siblings are distinct. A vertex is \emph{valid} if its word is
square-free. For a child $uz$ of a valid vertex $u$, use the following filter.

\entry{1}{Reject if $uz$ ends in a square of period at most $p$. Here the period
of $XX$ means $|X|$.}
\entry{2}{Reject if $S(uz)$ contains any square.}

Every valid child passes. Call an invalid child of a valid vertex that passes the
filter a \emph{first error}. Every such word ends in a square $XX$ with $|X|>p$
and $X$ containing at least four symbols. Otherwise the first or second test
would reject it. Choose one such square for each first error.

\subsection*{A local inequality}
Fix the tree and its depth $n$. At a vertex $u$ put $j=n-|u|$, the number of
steps still to be taken. Give every valid vertex and first error a nonnegative
potential $H_j(u)$, and each edge ending at $uz$ a nonnegative fee $f(uz)$.
Write $B(u)$ for the outgoing list. We require $H_n(\ee)=T_n$, $H_0\le1$ at
valid leaves, and at every valid internal vertex
\begin{equation}
 H_j(u)\ \le\
 \sum_{\substack{z\in B(u)\\uz\text{ passes}}}
     \pos{H_{j-1}(uz)-f(uz)W_{j-1}} .                 \tag{3}
\end{equation}
The notation $[x]_+$ means $\max(x,0)$. Fees will be zero on every edge that
is not fresh. The two components of a fresh fee will be specified separately.

\subsection*{How to bound the errors}
Starting at the root, keep only positive summands of (3) and stop each branch
at the first error or at depth $n$. Sum over all retained valid internal vertices.
Every internal potential except the root cancels. Thus $T_n$ is at most
\begin{align*}
 &\#\{\text{retained valid leaves}\}
     +\sum_{\text{retained errors }w}\pos{H_k(w)-f(w)W_k}\\[-2pt]
 &\hspace{36mm} -\sum_{\text{retained valid edges }v} f(v)W_{n-|v|},
 \qquad k=n-|w|\ \text{in the first sum}.
\end{align*}
It suffices to assign each error's \emph{net cost}, the positive part just displayed,
to valid edges strictly above it. Every such edge survives if the error survives.
We may therefore bound the load at each edge using \emph{all} first errors.

In particular the incoming fee of a first error reduces its own cost. This fee
will never be needed by any other error, since every edge used to pay for
a descendant ends at a valid vertex.

\parttitle{3}{Two edges in a missed square}
Write the chosen error as $w=PXX$ and put $q=|X|$. Let $t$ be the position
of the last fresh edge in the first $X$, numbering the whole word from one.
The first occurrence of a fourth distinct letter within $X$ is fresh, so $t$
exists and at least three letters have already occurred inside this copy.

\subsection*{The first edge}
Immediately after $t$ the longest ternary suffix is a word $s$ of one of the
two forms $\word{012},\word{0102}$ up to renaming. Indeed, just before $t$
the last three letters are all different or have the form $\word{010}$. In the
second case the preceding fourth letter is available in $X$ and differs from
both letters of $\word{010}$, since adjacent equality and $\word{1010}$ are
forbidden. Thus in both cases $s$ is preceded inside $X$ by a letter outside
its palette $D$. Write $c=|s|$.

If $r$ letters $y$ remain in the first copy, all of $y$ lies in $D$, by the choice
of $t$. Put $U=sy$. The longest ternary suffix is $U$ both at the end of the
first copy and at $w$. The outsider immediately preceding it is copied too.

\subsection*{The echo}
Let $x$ be the first letter of $X$ outside $D$, at position $h$ within the block.
Write $X=ZxV$ and $a=t-(|P|+h)$. Then $Z$ uses only letters of $D$.
The copy of $x$ at $t'=|P|+q+h$ is fresh, since the preceding ternary suffix is
$UZ$. Both $t,t'$ are valid edges, with $|V|\ge |U|\ge3$. We have
\begin{equation}
 a\ge c,\quad q=a+r+h,\quad t'=t+r+h,\quad
 e=|UZ|=c+r+h-1<q .                                   \tag{4}
\end{equation}

\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering
\begin{tikzpicture}[x=4.9mm,y=6.4mm,line cap=round]
  \foreach \i in {0,14}{
    \fill[wash,rounded corners=1pt] (\i+7.54,-.45) rectangle (\i+14.46,.45);
    \foreach \v [count=\j from 1] in {0,1,0,2,0,1,2,1,0,1,3,1,0,3}{
      \node[font=\ttfamily\small,text=ink] at (\i+\j,0) {\v};}
    \draw[muted,line width=.6pt] (\i+.64,.71)--(\i+3.36,.71);
    \node[font=\small,text=muted] at (\i+2,1.15) {$Z$};
    \draw[jade,line width=.6pt] (\i+7.7,.71)--(\i+14.3,.71);
    \node[font=\small,text=jade] at (\i+11,1.15) {$U$};}
  \draw[thinrule] (14.5,-.7)--(14.5,1.4);
  \foreach \j/\z in {4/{t-a},11/t,18/{t'}} {
    \draw[clay,line width=.8pt,rounded corners=1.3pt] (\j-.39,-.40) rectangle (\j+.39,.40);
    \node[text=clay,font=\small] at (\j,-.98) {$\z$};}
\end{tikzpicture}
\par}\vspace{5pt}
\figcaption{2}{A square of period fourteen. Here $P=\ee$, $s=\word{1013}$, $y=\word{103}$ and $Z=\word{010}$.
The palette is $\{0,1,3\}$. The first $\word{2}$ lies seven places before
$t=11$, and its copy at $t'=18$ ends the second charged edge.
The complete square is the first repetition.}
\end{minipage}\par\addvspace{4pt}

\subsection*{Reading the parameters}
Here $q=14$, $h=4$, $a=7$, $r=3$ and $c=4$.
At the end of the first copy the ternary suffix is $\word{1013103}$. Its length
grows from seven to ten while the second copy spells $\word{010}$.
Then $\word{2}$ arrives and changes the palette. By this point the last four
letters agree with those fourteen places earlier. To finish the square,
the remaining ten letters have to be $\word{0121013103}$.

\parttitle{4}{Disjoint intervals pay for the echo}

At the prefix ending at $t'$ put $j'=n-t'$ and $m=\max(p,e)+1$. Both are fixed
by that prefix, regardless of the periods of the errors it pays for. Choose a rate
$\rho=\rho(j')\ge0$. We allocate to the particular error with parameters $q,h$
the following amount from this edge, where $l=\max(2,h)$:
\begin{equation}
    \rho W_{j'}\,\beta^{m-q}(1-\beta^{-l}).               \tag{5}
\end{equation}

\subsection*{A period can occur only once}
The longest suffix of the prefix through $t'$ that agrees with its translate
$q$ positions earlier has length exactly $h$. It includes $Zx$. One additional
matching letter would give the same square shifted one place to the left,
contradicting validity of the parent of $w$. When $P$ is empty there is no
earlier letter to compare. Thus $q$ determines $h$ at this edge. The remaining
$q-h$ letters are forced, being a copy of $V$. Since labels are distinct at each
vertex, this prescribes at most one path, even under an adaptive rule.

For two periods $q_1<q_2$ the occurrence of $x$ at offset $q_2$ cannot be in
the $h_1-1$ letters preceding the occurrence at offset $q_1$: those letters
are in the current palette before the echo and $x$ is outside it. Nor can the two
occurrences be adjacent. Therefore $q_2-q_1\ge\max(2,h_1)$. By (4),
$q\ge m$. The intervals $[q,q+l)$ are disjoint and lie in $[m,\infty)$.
Telescoping the differences $\beta^{-q}-\beta^{-(q+l)}$ shows that (5) costs
at most $\rho W_{j'}$ in total at the edge.

\subsection*{The remaining amount}
Put $k=n-|w|$. Suppose that $M(U)W_k$ bounds the net cost at $w$.
We refine $M_0$ to such an $M$ below. From (4) we obtain
\[
  j'=k+q-h=k+a+r,\qquad n-t=k+q+r=k+a+2r+h .
\]
In view of (1), payment (5) is at least
$\rho W_k\beta^{m-h}(1-\beta^{-l})$. Since $m-h=\max(p+1-h,c+r)$,
the remainder can be met by taking from the first edge $t$ at most
\begin{equation}
 W_{n-t}\,\beta^{-a-2r-h}\,
 \pos{M(U)-\rho\,\beta^{\max(p+1-h,c+r)}
                       (1-\beta^{-\max(2,h)})}.            \tag{6}
\end{equation}
This uses (1) again to replace $W_k$ by $W_{n-t}\beta^{-(q+r)}$.
The second rate will usually be $0.075$. For exceptional small $j'$ we
charge less at the echo and use the exact short-horizon bound at the error.

\parttitle{5}{Pricing the first edge}

Fix the prefix ending at $t$. Read backwards, assigning offset zero to the new
letter. For each outsider at offset $a\ge c$, let $Y$ be the maximal string on
$D$ immediately \emph{before} this outsider, written in chronological order.
The shape $s$ fixes the renaming of $D$ to $\{0,1,2\}$.

\subsection*{All possible descendants}
For this outsider sum (6), divided by $W_{n-t}\beta^{-a}$, over square-free
$U=sy$ on $D$, $r=|y|\ge0$, and $1\le h\le |Y|+1$. Use only terms satisfying
the following tests. Write $Z$ for the suffix of $Y$ of length $h-1$.

\entry{1}{$a+r+h>p$, since a shorter square is caught by the filter.}
\entry{2}{$UZ$ is square-free, since it ends immediately before the echo.}
\entry{3}{If $|Y|\ge h$, the letter immediately preceding $Z$ in $Y$ differs from
the last letter of $U$, by maximality of the match in Section 4.}

Call the sum $d_c(a,Y)$, allowing upper bounds on individual terms.
Every needed first payment is included. A given $(a,U,h)$ prescribes $y$,
the starting point of $X$ and the whole second copy. It can contribute to at
most one error below this prefix. Extra terms are harmless.

\subsection*{Fees and exceptional horizons}
Take $\rho(j')=0.075$ except for
\[
   \rho(4)=\rho(5)=0,\qquad \rho(6)=0.070,\qquad \rho(9)=0.064 .
\]
In the ordinary term use the rate $0.075$ and $M(U)$.
Also try each exceptional $j'$ for which $k=j'-a-r\ge0$, replacing $M(U)$ by
$F(U,k)/W_k$ and using the corresponding rate. Keep the largest resulting
term, with its positive part. These cases have $|U|=c+r\le j'\le9$.
The error potential in Section 7 is at most $F(U,k)$ for such $k$.

We charge the first component on a fresh edge whenever $n-t\ge p+1$, as
$q+r\ge p+1$. For the second component the prefix before the edge must
contain the whole first copy, and $j'\ge q-h=a+r\ge3$. Also
$h\le e-2$, so $j'\ge p+3-e$. Accordingly for a mixed parent we charge
$\rho(j')$ whenever its length is at least $p$ and $j'+e\ge p+3$. For the
other parents we use the safe overestimate $\rho(j')$ whenever their length
is at least $p-1$ and $j'\ge3$. The two components add and are measured in
units of $W$ at the child horizon. Each component is zero outside its stated conditions.

\subsection*{5.1\enspace From an infinite sum to a finite scan}

\subsection*{The two smaller caps}
For $r=0$ the terminal edge is itself fresh. Indeed the preceding three distinct
letters before $t$ already occur within the first $X$, and are seen again
in the same order before its copy. At $k\ge13$ the terminal's own second
fee is $0.075$. Its parent has length greater than $p$ and a ternary suffix
of length at least three. Both charging rules apply in their respective cases.

Thus for $U=\word{012}$ or $\word{0102}$ use
\[
 M(U)=\max\left\{M_0(U)-0.075,\ \max_{0\le k<13} F(U,k)/W_k\right\}
\]
rounded up to millionths. This gives $0.926171$ and $0.765499$, respectively.
Neither key can occur for $r>0$: the only other way to reach length four
starts with three different letters. For all other histories use $M=M_0$.
The reduction applies only to the net cost in (6).

\subsection*{Computing the sum at one outsider}
For the ordinary rate, stop increasing $r$ as soon as
$0.075\beta^{c+r}(1-\beta^{-2})$ exceeds the largest cap. For the exceptions
also include all $c+r\le9$. Keep $|Z|\le H=28$. For each fixed $r,U,h$ at
most one $Z$ fits $Y$. Hence the discarded terms in $d_c$ cost at most
\[
 \frac{\beta^{-H-2}}{1-\beta^{-1}}
 \sum_{\text{retained }r}\beta^{-2r}\sum_U M(U).
\]
Here one may omit individual $U$ whose terms are identically zero. For every
retained $Z$ with $UZ$ square-free, add its term at $Z$ and subtract the same
number at $\operatorname{last}(U)Z$. Summing over suffixes of $Y$ implements
test 3. At depth $H$ omit the subtraction, giving an upper bound valid for
every longer $Y$. The suffix tree contains $86\,410$ words, including $\ee$.

\subsection*{Looking beyond the window}
Suppress $c$. For $a\ge p$ the table $d(a,Y)$ no longer depends on $a$.
For $c\le a\le p$ construct $R$ with
\begin{align*}
 R(a,Y)&\ge d(a,Y)+\beta^{-1-|Y|}
        R\bigl(\min(p,a+1+|Y|),\ee\bigr),\\
 R(a,Y)&\ge R(a,zY)\qquad\text{for each legal prepend }z .
\end{align*}
At $a=p$ start with $R(p,\ee)$ at least the maximum of
$d(p,Y)/(1-\beta^{-1-|Y|})$. Compute the other entries in descending order
of $a$, taking the maximum over legal completions of the observed suffix.
Beyond depth $H$, the retained sum is constant and the discount only improves.

\parttitle{6}{What a state has to remember}

Each completed block of the backwards scan contributes $\beta^{-a}d(a,Y)$.
If the scan reaches the beginning of the word before filling its $p$ positions,
use this value for the final block too. In a full window use $\beta^{-a}R(a,Y)$
for the last block, where $Y$ is the portion visible so far. The inequalities
in Section 5.1 prove by induction on the unseen prefix that this covers the
entire remaining cost, including any earlier outsiders. The first outsider
is at offset $c$ in the window ending at $t$. The $2\,580$ pairs of stored
prices include the factor $\beta^{-a}$ and are rounded up to millionths.

\subsection*{Pure and mixed vertices}
A vertex is \emph{pure} when it has used at most three symbols in total or
$|S(u)|\ge p$. Set $H_j(u)=F(S(u),j)$ there. Otherwise it is \emph{mixed}.
Use the following state for mixed vertices.

\entry{1}{Store $n_*=\min(p,|u|)$ and the newest $n_*$ letters, latest first.
Use ranks $0,1,2$ in order of recency among distinct letters. Every outsider
gets the code $3$. Pad to length $p$ with distinct absent symbols.}
\entry{2}{For each $1\le i\le p$ store the length $r_i$ of the longest suffix
matching its translate $i$ places earlier. A valid parent has $r_i<i$.}

For a proposed next letter let its \emph{mask} be its set of positions in the window,
numbered $0$ to $n_*-1$. Its new overlap at $i$ is $r_i+1$ if the mask contains
$i-1$, zero otherwise. If the result reaches $i$, reject. The recency order
moves the chosen letter to the front, preserving the relative order of the rest
and replacing any fourth rank by code $3$.

The new ternary suffix grows by one on an old move, or resets to length three
or four on a fresh move. It has length at most $p$, so the overlap check
already enforces the second filter. At length $p$ return to the pure rule.
The reset shapes $\word{012}$ and $\word{0102}$ read in reverse recency ranks
as $\word{012}$ and $\word{0121}$. Thus on the new palette ranks $(0,1,2)$
translate to $(2,1,0)$ or $(2,0,1)$, respectively. The ranks in the new window
supply the entire backwards scan for the first fee. The previous suffix length
and $n_*$ suffice for the second fee.

\subsection*{Why masks can be enumerated}
Old letters have known masks. A fresh mask lies among the outsiders and can
be empty. Join positions known equal from ranks $0,1,2$ or recorded overlaps.
A true mask is a union of the resulting classes. We need only a superset of
the possible masks.

\subsection*{6.1\enspace From masks to a local inequality}
Exclude a candidate fresh mask in the following three cases.

\entry{1}{It contains two adjacent positions, which would already form a square.}
\entry{2}{It covers both positions $r_i$ and $i+r_i$ when both are in the
window, contradicting the first mismatch after the recorded overlap.}
\entry{3}{In two consecutive equally long blocks inside the window, every
aligned pair is already joined or has both positions in the mask. This would
again force a square in the parent.}

These exclusions never remove a true mask. Padding adds no possible
occurrences, and no forced match in a real state uses a padded position.
The computation starts from the pure-to-mixed transitions below and closes
the states under these rules. In particular it does not assume every state
it examines comes from an actual word.

\subsection*{Two actions at a mixed vertex}
The last letter would be rejected. Every three-element list contains at least
two other letters, and their masks are disjoint. Assign zero to a rejected move,
retaining its mask. Otherwise give it the corresponding summand in (3).
The minimum sum over all pairs with disjoint masks is a lower bound on the
right side of (3). Allowing the empty mask to pair with itself is necessary:
both actual letters might be absent from the window. All contributions are
nonnegative. This test uses no information about the lists at the two children.

\subsection*{Returning to the exact count}
At a pure vertex with three letters on its palette, an old move has its exact
ternary contribution $F(S(u)z,j-1)$. If $|S(u)|\ge p$, a new square of
period at most $p$ on an old move has its last half entirely on the palette.
The first half uses the same letters, so the whole square is seen by the
ternary suffix. A pure vertex containing only three letters is immediate.

For a fresh move from a pure vertex, the preceding $p-1$ letters, or the history when
shorter, are ternary. The new letter has empty mask there. No overlap of
period at most $p$ can survive, since the full previous $p$ letters, if present,
are also on the palette. Call the retained preceding word $s$. Checking
\begin{equation}
  \pos{H_{j-1}(uz)-f(uz)W_{j-1}}\ \ge\ \max_{x\text{ old}} F(sx,j-1)
                                                               \tag{7}
\end{equation}
for each fresh reset suffices. Each omitted old letter can be paired with a
different fresh letter, and suffix inclusion bounds the omitted contribution.
The check uses all 159 possible $s$ of lengths $3$ to $12$ with three letters.
Even when $|s|=12$ we charge the second fee as for a longer pure history.

\parttitle{7}{One vector for every large horizon}

Before three distinct letters occur, only $\ee,\word{0},\word{01},\word{010}$
are possible, up to renaming. At the root every child is equivalent. After
$\word{0}$ a new letter does at least as well as a repeat. After $\word{01}$
use $F(\word{012},j)\ge F(\word{010},j)$, checked directly for $j<50$ and by
$0.999008>0.628653$ in (2) thereafter. After $\word{010}$ only a new
letter can survive. These observations settle (3) for the remaining pure cases.

\subsection*{The integer units}
Let $K=10^8$. For $0\le j<50$ let $L_j$ be the largest power of two no greater
than $K/W_j$. Each mixed value is represented by an integer $v_j$ through
$H_j=v_j/L_j$, initially $v_0=L_0$. For $j\ge50$ use a \emph{single} vector $v$
through $H_j=vW_j/K$. Cap the entries at $F(S,j)L_j$ for short horizons and
$Ku_S$ thereafter. Both are integers. This proves the caps assumed in
Sections 4 and 5, including the exact short caps for exceptional horizons.

When computing contributions at child horizon $j$, use the exact pure
counts in short steps. For long steps use $K\ell_S$ for a pure child in a
pair and $Ku_{sx}$ for a legal old alternative in (7), zero for an illegal one.
Pure potentials remain the exact counts. Multiply fees in millionths by
$\lceil W_jL_j\rceil/10^6$ in short steps and by $K/10^6$ in long steps,
rounding up. The two fee components may be rounded separately or together.
Take positive parts after subtraction.

\subsection*{The transition to a permanent lower bound}
Let $b$ be the minimum pair sum at a mixed state in these child units. Round
down $b$ times the factor below and clip to the parent cap:
\[
\begin{array}{ll}
 L_{j+1}/L_j & j+1<50,\\[2pt]
 K/\lceil W_{50}L_{49}\rceil & j+1=50,\\[2pt]
 1/A & j\ge50 .
\end{array}
\]
The last line uses $W_{j+1}\le A W_j$. Start the stationary vector at the
transition from 49 to 50. Sweep repeatedly, replacing each entry by the
minimum of its current value and the new bound. An unchanged sweep verifies
all inequalities against the \emph{same} vector, even with in-place updates.
Decreases preserve the bound at the transition. Check (7) at each short
horizon and on the final vector.

The unchanged sweep and the checks of (7) are reported in Section 10.
Together with (1) and (2) they prove (3) at every horizon. The two payments
therefore prove the theorem, subject to the reference estimates and the
finite computations that follow.

\parttitle{8}{A common scale for ternary counts}

Here we specialize Rosenfeld's overlap construction and long-square deletion argument \cite[Sections 4--5]{2} to a fixed alphabet. Set $b=36$. Keep the last $b$ letters, or all
available letters if fewer, newest first and renamed in order of first appearance.
For $1\le i\le b$ also keep the matching lengths $r_i$ of Section 6. Reaching
$r_i=i$ rejects a transition. Let $Q$ be the matrix counting remaining
transitions, retaining multiplicities. Thus the empty state has three moves
to the unique one-letter state.

Let $U_n$ be the row of counts of genuinely square-free words of length $n$
by state. Write $e_0=U_0$ and $E_n=U_{n-1}Q-U_n$ for $n\ge1$. The key
componentwise estimate is
\begin{equation}
 0\le E_n\le\sum_{\substack{q>b\\2q\le n}} U_{n-q}.       \tag{8}
\end{equation}
A word counted by $E_n$ ends in $XX$ for some $q=|X|>b$. Its parent
is square-free. For each $i\le b$ the match length at the end of either copy
of $X$ satisfies $i+r_i<q$. Otherwise $X$ has period $i$. Its equal prefix
and suffix of length $q-i$ then form a square across the centre of $XX$,
ending before the last letter. Thus the last copy of $X$ determines every
stored letter, match and preceding mismatch. Deleting this copy preserves
the state. Given $q$, the shorter word recovers the longer one uniquely,
which proves (8).

\subsection*{An almost invariant weight}
With $\mathbf1$ the all-ones column put
\[
 f=Q^{120}\mathbf1,\quad Z_j=Q^jf,\quad R_*=40\,956\,113\,984\,280,
 \qquad W_j=\frac{U_j f}{6R_*}.
\]
The checker verifies $\alpha f\le Qf\le A f$ with $\alpha=1.301769$.
We have $W_0>0$ and $\alpha-\beta^{1-b}/(\beta-1)\ge\beta$. Assuming
the lower growth bound up to $n-1$, (8) gives
\[
  A W_{n-1}\ge W_n\ge
  \alpha W_{n-1}-\sum_{\substack{q>b\\2q\le n}}W_{n-q}
  \ge\left(\alpha-\sum_{q>b}\beta^{1-q}\right)W_{n-1}.
\]
This proves (1) by induction. The finite row $U_n=e_0 Q^n$ is exact for
$n\le73$, because the first omitted square needs at least $74$ letters.

\subsection*{Reversal}
Normalize $s$ by first appearance from left to right. For $3\le l=|s|\le13$, let $I_s$
indicate states whose stored string starts with $s$. Reversing the entire word
and permuting the alphabet gives
\[
                   U_{k+l}I_s=6F(s,k).
\]
There are six images because $s$ uses at least two letters. This is why $s$
is read as written even though the states store newest letters first.

\parttitle{9}{Keeping cancellation in the error bound}

Fix $s$. The short counts through $k=50$ are exact since $k+l\le63$.
If $F(s,50)=0$, every longer count is zero as well. Otherwise put
\[
 d=\left\lfloor\frac{e_0 Z_{50}}{6F(s,50)}\right\rfloor,\qquad
 C_j=Q^{j+l}I_s,\qquad
 g_j=dC_j-\mathbf1_{\{j\ge0\}} Z_j,\qquad j\ge-l .
\]
Omit the second term for $j<0$. The integer $d$ is positive, and $R_*$ is
its value at $\word{012}$. The choice centres the comparison near zero.
For $k\ge50$ set $M=84$, $T=100$ and $m=\min(M,k)$. Expanding both
rows to the common time $k-m$ gives the exact identity
\begin{equation}
 6dF(s,k)-U_k f=U_{k-m}g_m-\sum_{j=-l}^{m-1}E_{k-j}g_j . \tag{9}
\end{equation}

\subsection*{Bounding the first term}
Find $L\le1\le H$ such that $L Z_M\le dC_M\le H Z_M$ in all coordinates.
Also require these inequalities in the empty coordinate at every index
$50\le m<M$. These finite comparisons suffice since $m<M$ implies
$U_{k-m}=e_0$. With $D=A/\beta$, (1) yields
\[
 -(1-L)D^M\le\frac{U_{k-m}g_m}{U_k f}\le(H-1)D^M .
\]
Indeed $Z_m\le A^m f$ and $U_{k-m}f\le\beta^{-m}U_kf$.

\subsection*{Keeping the signs together}
Taking absolute values before forming $g_j$ would discard the cancellation
between two large continuation counts. Instead propagate the positive and
negative parts of their \emph{difference}. For $t\ge0$ set
\begin{equation}
 D_t^\pm=\sum_{j=-l}^{\min(t,M-1)} Q^{t-j}\pos{\pm g_j}. \tag{10}
\end{equation}
The negative indices contribute $ld C_0$ to $D_0^+$ and zero to $D_0^-$.
For later times multiply by $Q$ and add the new term when $t<M$.
The checker needs to store only the plus column, since for $a=\min(t+1,M)$
\[
                 D_t^-=D_t^+ + aZ_t-(a+l)dC_t .
\]
This follows by subtracting the two sums in (10) term by term.
Choose $P,N\ge0$ bounding $D_T^+\le P Z_T$ and $D_T^-\le N Z_T$ in
every coordinate, and bounding the empty coordinates in the same way for
$b+1-l\le t<T$.

\subsection*{9.1\enspace Summing over the missed periods}

Fix a period $q>b$ in (8). It can contribute in (9) only at indices with
$k-j\ge2q$. If any exist, then $k-q\ge q-l\ge b+1-l$.
Put $t=\min(T,k-q)$. Every contributing $j$ satisfies $j\le t$ since
$j<M\le T$ and $j\le k-2q$. Iterating $U_{a+1}\le U_a Q$ gives
\[
 U_{k-q-j}\ \le\ U_{k-q-t} Q^{t-j}.
\]
As all entries on the right are nonnegative, we may enlarge the set of
indices to the full range in (10). The contribution of this period to the
positive part of the error sum is therefore at most $U_{k-q-t}D_t^+$.
When $t<T$, the row is $e_0$, so our empty-coordinate bounds suffice.
Using (1) again,
\[
 \frac{U_{k-q-t}D_t^+}{U_k f}
 \ \le\ P\,\frac{U_{k-q-t}Z_t}{U_k f}
 \ \le\ P D^T\beta^{-q}.
\]
The corresponding negative part is bounded with $N$ in place of $P$.
Write $J=D^T\beta^{-b}/(\beta-1)$. Summing over all $q>b$, recalling the
minus sign in (9), and multiplying by $R_*/d$ proves
\begin{equation}
 \frac{R_*}{d}\bigl(1-(1-L)D^M-PJ\bigr)
 \ \le\ \frac{F(s,k)}{W_k}\ \le\
 \frac{R_*}{d}\bigl(1+(H-1)D^M+NJ\bigr).                \tag{11}
\end{equation}
The lower bound may be raised to zero. Round $L,H,P,N$ outwards on a
grid of $10^{-8}$, then evaluate (11) with exact fractions and round the
endpoints outwards to millionths. This is (2).

\subsection*{Why the quotient preserves every comparison}
The automaton has $463\,046$ states. Start by grouping states according to
the first $13$ stored symbols, or the complete stored string if shorter.
Refine a group by the multiset of child groups, repeating until stable.
The empty state is a singleton with its extra multiplicity handled separately.
A missing transition contributes zero.

In the resulting $352\,241$ groups all members have the same number of
transitions to each other group. Hence $Q$ preserves vectors constant on
groups, as does taking the positive part. Every $I_s$ and $\mathbf1$ is such
a vector. Consequently every operation in Sections 8 and 9 agrees with the
calculation on the full graph. This argument does not require that the
quotient remember square-freeness for arbitrary future lengths.

\parttitle{10}{Verification and reproducibility}
\label{sec:replay}
The companion source contains a single entry point. Run
\lean{python3 verify.py} in its folder \lean{computations/three-letters}, with Python 3.10 or later and a
C++20 compiler supporting unsigned 128-bit integers. The script works in a
temporary directory, rebuilds both tables, compares them byte for byte with
the supplied data, and checks the finite and stationary inequalities.
All decisions in the proof use integer or rational comparisons.

\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
\textsf{\textbf{Calculation}}&\textsf{\textbf{Size}}&\textsf{\textbf{Check}}\\
\midrule
Ternary histories & $217$ & $10\,850$ short counts and $434$ endpoints\\
First fees & $2\,580$ pairs & Both reset shapes, depth $28$\\
Mixed states & $1\,627\,781$ & $24\,245\,574$ actions\\
Fresh resets & $159$ & All short steps and the stationary vector\\
Final sweep & $117$ & Maximum entry decrease $0$\\
\bottomrule
\end{tabular}
\end{center}

Numbering sweeps from zero, the first unchanged sweep has minimum margin
$4\,362\,263$ in units of $10^{-8}$ in the stationary checks of (7). The graph
includes $57$ further pure states and a zero sink. An independent implementation
using synchronous updates found an unchanged vector and checked
$130\,905\,636$ admissible pairs at each of the two boundaries, from horizon
$49$ to $50$ and from the stationary vector to itself. The number of sweeps
is immaterial: only the inequalities on the final vector and its initial upper
bound are used. This completes the proof. \sq

\subsection*{What Lean checks}
The directory \lean{lean-three-letters} of the repository proves the fixed-list statement as
\lean{OMA.solution} and the adaptive statement as \lean{SquareFreeLists.adaptive},
against the catalogue definitions of the Left to Solve problem~\cite{3}, with Lean~4.37.1\
and a pinned Mathlib. After \lean{lake exe cache get}, the command \lean{python3 build.py -j 2} builds the project and prints the axioms of
these theorems and of those on cycles and in Section~12: only \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. No \lean{sorry}, \lean{native_decide} or custom axiom occurs.
Every module of the project was compiled from nothing in a fresh clone; only Mathlib came precompiled. This took a little more than three hours on one desktop machine, with at most $5.5$~GB of memory. The six main theorems are restated in \lean{Challenge.lean} using Mathlib only. That the same three letters at every vertex give exactly $T_n$ is \lean{Check.constant}, for lists of any size, in the project of~\cite{9} in the same repository. The page of this paper there lists further checks.

The corollary on cycles is proved in the namespace \lean{SquareFreeCycles}: \lean{count} and \lean{exists_colouring} for lists fixed in advance, and
\lean{adaptive_count} for lists revealed one at a time. The statements on graphs that become disjoint paths after $k$ vertices are deleted are in \lean{CheckPathsDeleted.lean}, which \lean{lake build CheckPathsDeleted} compiles. All these theorems depend on the same three axioms.

\subsection*{Arithmetic range}
On the ternary side, every continuation allowed at a state is itself allowed
from the empty state. The empty coordinate of $Q^i\mathbf1$ is checked below
$2^{100}$ through $i=221$, and below $2^{50}$ through $i=113$.
For $0\le t\le100$, $t+l\le113$, so $dC_t<2^{114}$ since $d<2^{64}$. Each propagated positive
part is bounded by $d C_t$, so $D_t^+\le(l+M)dC_t<2^{121}$. The checker
verifies room before scaling by $10^8$ or narrowing a quotient. All required
sums and growth tests fit in unsigned 128-bit integers.

On the mixed side every individual action contributes less than $3\cdot10^8$,
so pair sums fit in signed 32-bit integers. The first fee is checked below
$10^6$ in millionths, and the second is at most $75\,000$. Step numerators,
denominators and rounded weight multipliers are at most $2\cdot10^8$.
Products are evaluated in 64 bits. Equality of states is tested on the full
keys. Hash collisions have no effect on the verification.

\parttitle{11}{Notes on the proof and sources}
\subsection*{What the finite checks establish}
The executable reconstructs the reference histories, the truncated sums over
earlier outsiders, and a vector satisfying (3). The truncations have different
roles. Periods above $36$ enter the reference calculation through (8).
The first-payment scan at depth $28$ includes an explicit geometric remainder.
The mixed calculation keeps just $13$ letters since the two payments cover
all longer errors. No assertion about stabilization is inferred from small
changes in the vector.

A shorter way to check the argument by hand is to start with (3). Sections
2--5 reduce the global claim to local comparisons. Sections 6 and 7 explain
why every actual action occurs among the cases checked, and why one vector
covers all large horizons. Sections 8 and 9 supply exactly the two reference
estimates used in that reduction.

\subsection*{Relation to earlier work}
Rosenfeld's weighted counting method and its use of states that retain short
overlaps are central to this proof. The exact extremal question imposes an
additional constraint. On the unchanged alphabet there is no slack at all:
we must recover its exact continuation count. Using that count as the pure
potential, and assigning missed squares to two changes of palette, leaves
the fixed alphabet at equality. The disjointness argument for the echo and
the use of signed differences for the reference bounds make the remaining
finite comparisons possible.

On the desk of the Left to Solve problem \cite{3}, BeiningWu proposed on 19 December 2026 a sufficient condition for lists
fixed in advance (note 2902493). Let $w$ be a word on a three-letter alphabet $B$, and let $d$ be a letter outside $B$.
For every sequence of $k$ lists, $wd$ should have at least as many square-free continuations of length $k$ as $wx$ has inside $B$, for each
$x$ in $B$. The theorem for fixed lists then follows by induction on the length: a letter common to
the next list and $B$ is matched with itself, and each missing letter of $B$ with a new letter of the list. The note leaves the
condition unproved. It also gives an example in which a stronger one, comparison with the longest suffix on three letters, fails
for lists that depend on the word.

Our second derivation of the fixed-list theorem, in \lean{CheckChain.lean}, uses this criterion and this induction. Its hypothesis \lean{H2} is
the condition for words that already contain three letters, and \lean{H1} settles the words with only two, where the third letter of $B$ may have to replace a return to the first.
Both are proved from the tables of this paper, and Section 12 rests on them. The main proof, for adaptive lists, does not reduce the theorem to
the condition; it uses the potential and the fees of Sections 2--7. The pairing of
omitted letters with fresh ones after (7) is the same matching step.

Others on the desk worked on the problem before us. William7743 reported a reduction that merges letters never occurring in a common list, and
exact adaptive counts equal to $T_n$ through $n=26$ (note 2862394). survexman and hjamet reported finite tests without a
counterexample (notes 2850856 and 2885919), and hjamet had planned to test an adaptive comparison at a fresh letter (note 2885462).
The problem was proposed there by rpinho and formalized by ahmedeidmansy.

\parttitle{12}{Only constant lists attain the minimum}
\label{sec:rigid}
For lists that do not depend on earlier choices, the minimum in the theorem is
attained only by repeating one alphabet. For a sequence $L=(L_0,\dots,L_{n-1})$
of finite sets write $N(L)$ for the number of square-free words $w$ of length $n$
with $w_i\in L_i$ for every $i$.

\Needspace{8\baselineskip}\thmbox{THEOREM 12.1 (RIGIDITY)}{Let $n\ge1$ and let $L_0,\dots,L_{n-1}$ be sets of three letters each. If
$N(L)=T_n$, then $L_i=L_0$ for every $i$.}

The proof uses that $T_n>0$ for every $n$. This is Thue's theorem~\cite{4}: there are
square-free words of every length on three letters. It is proved in Lean as
well, as \lean{SquareFreeRigidity.ternaryCount_pos}. Let $t(k)$ be the Thue--Morse
sequence, the parity of the number of ones in the binary expansion of $k$. It contains no overlap, that is, no
factor $w$ followed by a second copy of $w$ and then by the first letter of $w$. Hence the word with letters
$t(k+1)-t(k)+1\in\{0,1,2\}$ has no square: summing the differences over a square
would give an overlap in $t$. In the catalogue definitions, where \lean{listCount} is $N(L)$ and \lean{ternaryCount} is $T_n$,
the formal statement reads

{\small
\begin{verbatim}
theorem SquareFreeRigidity.unconditional (n : ℕ) (hn : 1 ≤ n) (α : Type)
    (L : Fin n → Finset α) (hL : ∀ i, (L i).card = 3)
    (heq : listCount L = ternaryCount n) :
    ∀ i : Fin n, L i = L ⟨0, hn⟩
\end{verbatim}}

\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering
\begin{tikzpicture}[x=9mm,y=10mm,line cap=round,font=\sffamily\small]
  \begin{scope}
    \fill[ink] (0,0) circle (2.3pt);
    \node[above,color=ink] at (0,0.05) {$\cdots\word{1}\,\word{2}$};
    \foreach \x/\l in {-1/0,0/1}{
      \draw[jade,line width=.9pt] (0,0)--(\x,-1.3);
      \fill[jade] (\x,-1.3) circle (2pt);
      \node[below,color=jade] at (\x,-1.38) {\word{\l}};}
    \draw[clay,densely dotted,line width=.8pt] (0,0)--(1,-1.3);
    \draw[clay,line width=1pt] (.92,-1.38)--(1.08,-1.22) (.92,-1.22)--(1.08,-1.38);
    \node[below,color=clay] at (1,-1.42) {\word{2}};
    \node[color=muted] at (0,-2.35) {$L_i=\{0,1,2\}$: two live children};
  \end{scope}
  \begin{scope}[xshift=62mm]
    \fill[ink] (0,0) circle (2.3pt);
    \node[above,color=ink] at (0,0.05) {$\cdots\word{1}\,\word{2}$};
    \foreach \x/\l in {-1/0,0/1,1/3}{
      \draw[jade,line width=.9pt] (0,0)--(\x,-1.3);
      \fill[jade] (\x,-1.3) circle (2pt);
      \node[below,color=jade] at (\x,-1.38) {\word{\l}};}
    \node[color=muted] at (0,-2.35) {$L_i=\{0,1,3\}$: three live children};
  \end{scope}
\end{tikzpicture}
\par}\vspace{5pt}
\figcaption{3}{The two cases at a word ending in \word{12}. Offering the last letter \word{2}
again wastes a place in the list; offering \word{3} in its place gives a third continuation.}
\end{minipage}\par\addvspace{4pt}

\subsection*{Idea of the proof}
Repeating the letter just written creates the square $xx$ at once, so offering
that letter costs nothing. Any other letter opens a subtree that contains at
least one word whenever the current word can still be completed. Figure~3
shows the comparison at a word ending in \word{2}. For instance with $n=3$, the
lists $\{0,1,2\},\{0,1,2\},\{0,1,3\}$ leave $14$ words while $T_3=12$.

Suppose the first $i$ lists all equal $B=L_0$. Then every ternary square-free word
over $B$ is a path of the tree. The comparison theorem applies to every subtree,
so equality $N(L)=T_n$ passes to every prefix: each subtree attains the ternary
count of its own root. By the observation above, at a completable word ending in
$x$ the list $L_i$ must contain $x$. Square-free words of length $n$ over $B$ have
every letter of $B$ in position $i-1$, by renaming letters. Hence $L_i\supseteq B$,
and $L_i=B$ since both have three elements.

The formal proof uses the two rooted comparisons of the reduction in
\lean{CheckChain.lean}, which follows BeiningWu's criterion (Section~11): three letters (\lean{H1}, continuing \word{012} is never
worse than \word{010}) and a first fourth letter (\lean{H2}). Both are proved there
from the verified tables as \lean{SquareFreeLists.Rooted.h1} and \lean{.h2}.

\subsection*{What was checked}
The file \lean{CheckChain.lean}, with $1\,194$ lines, is part of the ordinary build of the main proof (Section~10). In the namespace
\lean{SquareFreeRigidity} it has Thue's theorem as \lean{ternaryCount_pos}, the rigidity theorem with \lean{H1} and \lean{H2} as hypotheses as
\lean{rigidity}, and Theorem~12.1 as \lean{unconditional}. All use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

A brute-force search agrees for short words: among all fixed list
sequences over six letters for $n\le5$ and over five letters for $n=6$, no
non-constant sequence attains $T_n$ (\lean{experiments/unique.py}).

Theorem 12.1 does not extend verbatim to adaptive lists. Below a word with no
completion the lists are unrestricted, and before three letters have appeared
different branches may introduce different letters, without losing words.

\parttitle{13}{Computational evidence}
\label{sec:evidence}
\textit{This section reports exact computations, which are not checked in Lean.
They led to the conjecture that is now Theorem~13.1.}

Fix a list size $q\ge3$. Let $A_q(u,k)$ be the minimum number of square-free
continuations of length $k$ after the word $u$, when an adversary offers $q$
letters at each step and may see the whole word, and let $F_q(u,k)$ be the
number of continuations inside one fixed $q$-letter alphabet containing the
letters of $u$. The program \lean{experiments/qgame.cpp} (driver \lean{runq.py})
computes both exactly, in integers, on every square-free word up to renaming of
letters, for $q=3,4,5,6$ and total length up to $13$ ($3\,833\,635$ words).

\subsection*{Observations through length 13}
\entry{1}{\textbf{A fixed alphabet is optimal.} $A_q(u,k)=F_q(u,k)$ for $q=3,4,5,6$,
for every history $u$ on at most $q$ letters. The minima at length $13$ are
$342$, $604\,608$, $43\,220\,940$ and $968\,880\,960$.}
\entry{2}{\textbf{Fresh letters never help the adversary.} At every history and
remaining length in that range, continuing with a letter not used before leaves
at least as many words as continuing with some letter already used.}
\entry{3}{\textbf{Ties.} For $q=3$ a fresh letter after a word on three letters ties
with the best old letter only when at most $6$ letters remain after it; ties
occur with $0$, $1$, $2$, $4$, $5$ and $6$ letters remaining. The checker of
Section 10 gives a strict margin at every remaining length from $7$ to $49$ and
in the stationary range. So, granting that margin, an adaptive rule attaining
$T_n$ offers exactly the three letters already used at every completable word
on three letters with at least $8$ letters still to come. (The Lean proof only
states the comparison with $\le$.) For $q=4,5,6$ ties occur with up to $5$
letters remaining.}

\stmt{THEOREM 13.1}
For every $q\ge3$ and $n$, $q$-element lists, even adaptive ones, leave at least as
many square-free words of length $n$ as one fixed $q$-letter alphabet.\upr
For $q=3$ this is the theorem of this paper, and for $q\ge4$ it is \cite[Theorem~1]{9}. Both are proved in Lean.
So is the same comparison for lists of $q\ge3$ letters when cubes, or powers of any fixed exponent above~$2$, are forbidden instead of squares~\cite{10}.

\subsection*{The prefix trees do not embed}
A stronger approach would map the tree of ternary square-free words injectively
into the tree of compatible words, preserving prefixes. This fails even for
fixed lists. Over the alphabet $\{0,1,2,3\}$ with $n=18$, take any first list
containing \word{0}, followed by the $17$ lists that omit, in order, the letters
\word{10000000112000000}. Under the first letter there are $464$ ternary leaves
and $7\,581$ compatible leaves below \word{0}, yet no prefix-preserving injection
exists (\lean{experiments/tree-obstruction.py}, an exact recursive search). The
main theorem still gives the count inequality for this sequence; only the
tree strategy fails.

\subsection*{Changes}
\lead{Version 7.}
The statements in the introduction on graphs that become disjoint paths after some vertices are deleted are now proved in Lean. The source has moved to a
repository shared with~\cite{9} and~\cite{10}. The theorems and proofs are as in version 6.

\lead{Version 6.}
Section 11 now credits BeiningWu's criterion and matching argument, which the repository named but the paper did not, and other work on the
Left to Solve desk. The theorems and proofs are as in version 5.

\lead{Version 5.}
Conjecture 13.1 is now Theorem 13.1, proved for $q\ge4$ in~\cite{9}. The theorems and proofs of this paper are as in version 4.

\lead{Version 4.}
New corollary on cycles in the introduction, also proved in Lean. The Lean project moved to Lean~4.37.1 and was compiled from nothing.

\lead{Version 3.}
Theorem 12.1 no longer assumes $T_n>0$: Thue's theorem is proved in Lean.

\lead{Version 2.}
Sections 12 and 13 are new. Version 1 (21 December 2026) contained Sections 1--11.

\references
\bibentry{1}{Matthieu Rosenfeld,
\href{https://arxiv.org/abs/2104.09965}{\emph{Avoiding squares over words with lists of size three amongst four symbols}},
arXiv:2104.09965 (2021); Math.\ Comp. \textbf{91} (2022), 2489--2500,
\href{https://doi.org/10.1090/mcom/3732}{doi:10.1090/mcom/3732}. See the \href{\early}{discussion on page 10}
of both counting questions.}
\bibentry{2}{Matthieu Rosenfeld,
\href{https://arxiv.org/abs/2611.26768}{\emph{Avoiding squares over words with lists of size three}},
arXiv:2611.26768 (2026). See Theorems 1.1 and 1.2, the bounded-period
construction, and the counting question in \href{\question}{Section 8}.}
\bibentry{3}{Left to Solve,
\href{\lts}{\emph{Do identical three-letter lists minimize the number of square-free words?}}
The formal problem concerns lists fixed before the word is read. The notes cited by number are on its
\href{https://lefttosolve.com/api/desk/board?problem=square-free-words-from-three-letter-lists&since=0}{desk}.}
\bibentry{4}{Axel Thue, \emph{Über unendliche Zeichenreihen},
Norske Vid. Selsk. Skr. I Mat.-Nat. Kl. Christiania \textbf{7} (1906), 1--22.}

\bibentry{5}{Erika \v{S}krabu\v{l}\'akov\'a,
\href{https://arxiv.org/abs/1508.02559}{\emph{The Thue choice number versus the Thue chromatic number of graphs}},
arXiv:1508.02559 (2015). See Section 3.1.2.}
\bibentry{6}{David R. Wood, \href{https://arxiv.org/abs/2009.02001}{\emph{Nonrepetitive graph colouring}},
Electron.\ J.\ Combin., Dynamic Survey DS24 (2021). Numbering as in arXiv:2009.02001.}
\bibentry{7}{James D. Currie, \href{https://www.combinatorics.org/v9i1n10}{\emph{There are ternary circular square-free words of length $n$ for $n\ge18$}},
Electron.\ J.\ Combin.\ \textbf{9} (2002), N10. The six exceptions are stated in the introduction.}
\bibentry{8}{Vida Dujmovi\'c, Gwena\"el Joret, Jakub Kozik and David R. Wood,
\href{https://arxiv.org/abs/1112.5524}{\emph{Nonrepetitive colouring via entropy compression}}, arXiv:1112.5524. The question is among the open problems at the end.}
\bibentry{9}{Sinity, \href{https://hexagonmath.org/2612.06026}{\emph{Square-free words from large lists}}, Hexagon 2612.06026 (2026), with Lean proof.}
\bibentry{10}{Sinity, \href{https://hexagonmath.org/2612.06314}{\emph{Power-free words from lists}}, Hexagon 2612.06314 (2026), with Lean proof.}

\provenance{Sinity selected and directed this research project.
OpenAI Codex and Claude Fable agents developed and reviewed the mathematical
argument. Codex agents wrote the programs, formalized both theorems in Lean
and prepared this manuscript. The checker reports only the three standard
axioms. In version 2 a Claude agent proved the rigidity theorem in Lean and ran the
computations of Section 13; an independent search by another agent found no
non-constant minimizer for $n\le7$.
In version 3 Claude agents proved Thue's theorem in Lean. In version 4 a Claude agent noticed the corollary on cycles. No human mathematical review is claimed.}
\end{document}